\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{amsmath,amsthm,amssymb,mathtools,bm}
\usepackage{booktabs,array,longtable,tabularx,enumitem,graphicx,tikz,xcolor}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[letterpaper,textwidth=6.09in,textheight=8.86in,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\definecolor{mrink}{HTML}{173A48}
\usepackage[pdfencoding=auto,unicode=true,colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\Sym}{Sym}

\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\CC}{\mathbb C}
\definecolor{teal}{HTML}{087368}
\definecolor{rust}{HTML}{96381C}

\newcommand{\arref}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}

\definecolor{accent}{HTML}{175A57}
\hypersetup{pdftitle={Rank-three excluded minors for symmetric powers at every admissible size},pdfauthor={Kevin Cui},pdfkeywords={matroid representation, symmetric power, excluded minor, division ring, projective geometry},pdfsubject={Matroid theory},pdflang={en-US},pdfdisplaydoctitle=true}
\makeatletter
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\vbox{\hbox to\textwidth{\color{mrink}\footnotesize\sffamily Rank-three excluded minors for symmetric powers\hfil Kevin Cui\qquad\thepage}\vskip 4pt\hrule height .35pt}}\let\@evenhead\@oddhead}
\makeatother
\title{Rank-three excluded minors for symmetric powers at every admissible size}
\author{Kevin Cui}
\date{31 December 2026}
\begin{document}
\pagestyle{paper}
\thispagestyle{plain}
\noindent{\small\sffamily\bfseries\color{accent} PREPRINT\hfill 31 December 2026}\par
\vskip 6pt\hrule height .55pt\vskip 20pt
\begin{center}
{\LARGE\bfseries\color{mrink}Rank-three excluded minors\\for symmetric powers at every admissible size\par}
\vspace{11pt}
{\large Kevin Cui\par}
\end{center}
\medskip
\begin{quote}\small
\noindent\textbf{Abstract.} For every integer n at least nine, we construct a simple rank-three matroid on n points with no full-rank symmetric square and with all proper minors representable over fields. The same examples are excluded minors for the existence of a symmetric power in each fixed degree above one and for representability over some field. The lower bound on n is sharp. From twelve points onwards all proper minors can be represented over the rationals. We detect a missing incidence of a quadrangle by the rank of three unordered pairs and transport this rank along a chain of perspectivities. Exchanging two marks gives exponentially many nonisomorphic examples at each sufficiently large size, each representable over every noncommutative division ring and admitting compatible tensor powers in all degrees.

\end{quote}

\section{Introduction}
\label{B:intro}
Regard the columns of a field representation of a matroid as
linear forms and take their pairwise products, allowing repetitions.
The products with a fixed nonzero form carry a copy of the original
matroid. In rank three the whole square has rank six. An ordinary
symmetric power retains the full rank and the labelled copies
specified in Section~\ref{B:conventions}.

A matroid outside a minor-closed class is an excluded minor if
every proper minor lies in the class. We determine the possible
sizes of these obstructions in rank three.

\begin{theorem}[Size spectrum in rank three]\label{B:spectrum}
For every $n\ge9$ there is a simple rank-three matroid on $n$ points
with no ordinary symmetric square, all of whose proper minors are
field-representable. For $n\ge12$ the examples can be chosen with
every proper minor representable over $\QQ$. Thus the same examples
are excluded minors simultaneously for each of the following classes.
\begin{enumerate}[label=\textup{(\roman*)},nosep,topsep=3pt]
\item admitting an ordinary power of degree $d$, for each fixed $d\ge2$,
\item admitting all ordinary powers, equivalently an infinite compatible
sequence,
\item admitting arbitrarily many successive symmetric squares,
\item being representable over some field.
\end{enumerate}
For $n\ge12$ they are also excluded minors for rational representability.
No rank-three excluded minor for any of (i)--(iv) has fewer than
nine points.
\end{theorem}

\noindent
The representing field may depend on the minor. The lower
bound of nine concerns (i)--(iv). For example the seven-point
Fano plane already excludes a representation over $\QQ$.

\subsection{Why the square detects a missing incidence}
Join four points off a line in pairs, marking the intersections with
the line. Group the six marks into three pairs by taking opposite
joins. Once five incidences are present, we show that the sixth is
equivalent to a rank drop for just three elements in the putative
symmetric square (Theorem~\ref{B:involutiontest}). Two ends of a
construction can prescribe conflicting ranks. A sequence of
perspectivities propagates these ranks while allowing the size
to vary. After one point is deleted, a change of a single direction
or a break in the sequence resolves the conflict. The exceptional
size fifteen requires a point serving both as a centre of projection
and as a vertex of a quadrangle.

The test is insensitive to the order of each pair of marks.
Over a division ring the order of the factors in the sixth
direction matters. This discrepancy gives the following
quantitative refinement.

\begin{theorem}\label{B:introskew}
Let $\rho$ be the unique real root greater than one of
$\rho^7=\rho+1$. There is a constant $c>0$ such that, for every
$n\ge44$, at least $c\rho^n$ pairwise nonisomorphic simple
$3$-connected rank-three matroids on $n$ elements satisfy all
the following conditions.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item They have no ordinary symmetric square. All their proper
minors are representable over every infinite field.
\item They are representable over a division ring precisely when
that ring is noncommutative.
\item They have compatible, permutation-invariant tensor powers of
every degree.
\end{enumerate}
\end{theorem}

The explicit examples are $J(w)$ in Theorem~\ref{B:skew}. Over
each infinite field they admit multilinear representations in
every block size greater than one. They have algebraic
representations in exactly the positive characteristics
(Theorems~\ref{B:blocks} and~\ref{B:positive}). These properties
distinguish several representation conditions on the same
minimal obstructions.

\subsection{Scope and precedents}
Anderson \cite[Theorem~2.20]{Anderson} obtained infinitely many
forbidden minors for symmetric powers by using matroids of varying
ranks. There is also a long history of rank-three obstructions for
other representation classes. Gordon \cite[Corollary~10 and
Proposition~12]{Gordon} treated algebraic representability and
algebraic representability over the rationals. For further context
on linear representability see Mat\'u\v{s} \cite{Matus}.
Hiraishi and Moriyama \cite{HM} considered classes combining
orientability with representability over a fixed field. Theorem
\ref{B:spectrum} fixes the rank, determines the full range of
cardinalities, and imposes a simultaneous obstruction in the
symmetric square.

The earlier paper \emph{Tensor products, symmetric squares, and
matroid representability} \cite[Theorem~C]{Sprev} treats the
nine-point non-Pappus matroid. Its tensor powers and the rank
certificate excluding its square are starting results here. The
families in Theorem~\ref{B:introskew} have no non-Pappus minor
because every proper minor has a field representation. We extend
the commuting-copy construction of \cite{Sprev} to prescribed
matrix block sizes.

Section~\ref{B:involution} develops the local rank test and
Section~\ref{B:allsize} proves Theorem~\ref{B:spectrum}. The
ten-point example compares two overlapping squares in a partial
multiplication table. Section~\ref{B:tworows} studies a related
question when two rows of such a table are retained. It gives
an exact field criterion in terms of the lengths of alternating
paths and cycles, detected in one finite degree. Sections
\ref{B:commutators} and~\ref{B:algebraic} treat the exchanged
ends and the resulting representations. We include the details
of finite checks separately from the general arguments.

\section{Symmetric powers and short incidence certificates}
\label{B:conventions}

\newcommand{\Bpow}[2]{\mathcal P_{#1}(#2)}
\newcommand{\Bflat}[1]{\langle #1\rangle}

\subsection{Ranks, restrictions and contraction}
All matroids are finite. A field is commutative. For division rings
we use columns in right vector spaces. A line is a flat of rank
two. We denote closure by $\Bflat{S}$. For a simple rank-three
matroid, a list of lines of size at least three specifies all
dependencies among triples. Conversely, if no two listed subsets
have more than one point in common and no listed subset contains
the entire ground set, this prescription defines a simple
rank-three matroid on any ground set of at least three points.
Indeed a pair is on just one line after including all necessary
two-point lines. Any basis has a point outside that line, proving
basis exchange.

Let $M$ have ground set $E$ and rank $r$. Write
$\Bpow{j}{E}=\Sym^j E$ for the multisets of $j$ elements, using
monomial notation. We follow Anderson
\cite[Definition~2.12]{Anderson}. An ordinary symmetric power
through degree $d$ consists of matroids $Q_j$ on $\Bpow{j}{E}$,
$1\le j\le d$, with $Q_1=M$ and
\[
                          \rk Q_d=\binom{r+d-1}{d}.
\]
For any monomial $u$ of degree $d-j$ without a loop factor,
multiplication by $u$ identifies $Q_j$ with the restriction
of $Q_d$ to its $u$-multiples. Every monomial containing a loop
is a loop. The same rule between two lower levels follows by
multiplying both images up to degree $d$ by a common power of a
nonloop. If $r=0$, all the levels consist entirely of loops.
We refer to such a sequence as a witness. The unit monomial
is the only word of degree zero. In a square the $a$-row
consists of the pairs $ax$ for $x\in E$.

\begin{lemma}\label{B:basis}
For any basis $D$ of $M$, the monomials on $D$ form a basis in
each degree. Restricting to monomials on a given subset induces a
witness for the corresponding restriction. Every positive degree
at most $d$ is available by truncation.
\end{lemma}
\begin{proof}
A one-position substitution expresses each monomial as an element
of the closure of the words obtained by replacing that factor by
a basis element. Iterating gives spanning by the claimed
monomials. Their number gives independence in degree $d$.
In smaller positive degrees a common multiplier on $D$ shows
independence, except when the matroid has rank zero, where the
assertion is immediate. For restrictions extend each basis to
one of $M$.
\end{proof}

\begin{lemma}\label{B:contraction}
For a nonloop $z$ contract the monomials divisible by $z$ at
every level. On the remaining monomials the contractions give
a witness for $M/z$.
\end{lemma}
\begin{proof}
Here is the argument of \cite[Lemma~5.1]{Sprev}. On a basis
containing $z$, the monomials with factor $z$ span exactly the
set to be contracted up to closure. The complementary basis
monomials give the required ranks. For $a,z$ independent use a
basis containing both. The $a$-multiples and $z$-multiples are
spanned by their respective parts of the monomial basis.
After contracting the common part, the $az$-multiples, the two
remaining parts are independent together. Thus on the
$a$-multiples there is no further rank loss from contracting
the rest of the $z$-multiples. Cancelling $a$ gives precisely
the corresponding contraction one degree lower. For $a$ parallel
to $z$, its multiples become loops. This proves the multiplication
rule one factor at a time.
\end{proof}

It follows that ordinary powers of each degree form a minor-closed
existence condition. For repeated squaring, a minor
of the original matroid inherits a first square which is a
minor of the given first square. Induction gives the same
assertion at each subsequent stage. For a finite ground set the existence
of witnesses separately in every degree amounts to the existence
of one infinite sequence with every initial segment a witness.
Indeed, among the finitely many possible successors to any given
prefix with arbitrarily long continuations, one has the same
property. Choosing recursively proves the claim. Iterated squaring
has a different label set. The second square can distinguish
$(ab)(cd)$ from $(ac)(bd)$. Over a field, multiplication of
linear forms supplies ordinary powers in all degrees by
injectivity of multiplication by a nonzero form and the monomial
basis in the basis forms. The construction can also be iterated
on each successive square. The converse for iterated squaring
is \cite[Theorem~D]{Sprev}.

\subsection{Lines in a square}

\begin{lemma}[Hyperplane test]\label{B:hyperplane}
Let $L$ be a hyperplane of a positive-rank matroid with a
degree-$d$ witness. Then
\[
 H_d(L)=\{w\in \Bpow{d}{E}:\text{ at least one factor of }w
                                  \text{ belongs to }L\}
\]
is a hyperplane of $Q_d$.
\end{lemma}
\begin{proof}
This special case of \cite[Proposition~2.21]{Anderson} can be
seen directly. Extend a basis of $L$ by a point $x$ outside it.
All corresponding basis monomials except $x^d$ span $H_d(L)$
by substitution. If a monomial on the complement of $L$ lay
in their closure, one could replace each of its factors in turn
by $x$, since that factor together with $L$ spans the original
matroid. This would put $x^d$ in the same closure.
\end{proof}

\begin{corollary}[Four-line test]\label{B:pencil}
Let $R=\{r_0,r_1\}$ and $S=\{s_0,s_1\}$ be disjoint pairs in a
simple rank-three matroid. Suppose the line $L_{ij}$ through
$r_i,s_j$ contains neither of the other two points. If each
$L_{ij}$ contains a member of a third pair $\{t_0,t_1\}$
disjoint from both, then in every ordinary square
\[
                 \rk\{r_0r_1,s_0s_1,t_0t_1\}=2.
\]
\end{corollary}
\begin{proof}
The three products lie in all four hyperplanes $H_2(L_{ij})$.
Taking the hyperplanes in the order $00,01,10,11$, the
successive intersections decrease strictly. Indeed
$r_1^2,s_0^2,r_0^2,r_0s_0$, respectively, are in the previous
intersection but outside the next hyperplane. The final
intersection has rank at most $6-4=2$. The first two products
are independent by contraction of the multiples of $r_0$.
\end{proof}

This is the case of two rows and two columns of the rectangular
interpolation principle in the companion manuscript \cite[Theorem~2.4]{Latin}.
The four-line incidence also appears in the non-Desargues
argument of \cite[Section~5]{Sprev}. We give the short proof
above so that the constructions here need no interpolation
theorem for larger rectangles.

\subsection{Two coordinate conventions}
We shall use two configurations of three supporting lines. In a
vector space over a field, take independent columns $x,y,z$.
For lists of distinct nonzero scalars within each of the three
families put
\begin{equation}\label{B:mul}
     a_g=x-yg,\qquad b_h=y-zh,\qquad c_k=x-zk.
\end{equation}
The three pairs of vertices give the supporting lines.
The transversal $a_g b_h c_k$ is dependent exactly for $gh=k$.
This follows by adding $g b_h$ to $a_g$. Two points of a
single family span its side. A vertex and any two interior
points are collinear only on a side. Consequently there are
no further dependent triples. We also use the arrangement on
three concurrent lines given by independent $X,Y,W$ and
\begin{equation}\label{B:add}
           a_g=X+gW,\qquad b_h=Y+hW,\qquad c_k=X+Y+kW .
\end{equation}
Here the common point $W$ is unlabelled. The transversal rule
is $g+h=k$, including zero scalars, as seen by passing modulo
$W$ and then comparing its coefficient. These are the usual
multiplicative and additive models for nets on three supporting
lines \cite{FZnet}.

\section{Desargues' involution and transport along a line}
\label{B:involution}

\subsection{A local incidence equivalence}

Suppose four points off a line
determine six intersections on the line by joining them in pairs.
How much of the resulting algebra is visible in a single abstract
symmetric square? The following equivalence detects the last
intersection from the other five. Repetitions within an opposite
pair are important in applications.

Let $L$ be a line in a simple rank-three matroid. Mark points
\[
                      a,A,\quad b,B,\quad c,C
\]
on $L$. Points from different pairs must be distinct. Within each
pair we allow equality. Take four further points $3,4,5,6$ off $L$,
with every three independent. In strings such as $a34$, require
collinearity of the three indicated points. Assume
\begin{equation}\label{B:five}
               a34,\quad A56,\quad b35,\quad B46,\quad c36.
\end{equation}
The possible last incidence is $C45$. We use the same letters for
point labels in $M$ and factors of monomials in its square.

\begin{theorem}[Involution test]\label{B:involutiontest}
In every ordinary symmetric square $Q$ of $M$ under
\eqref{B:five},
\begin{equation}\label{B:iff}
       C45\text{ is collinear}\quad\Longleftrightarrow\quad
       \rk_Q\{aA,bB,cC\}=2 .
\end{equation}
Any two of the three products are independent, regardless of the
last incidence.
\end{theorem}

\begin{proof}
Contract the multiples of $a$ in $Q$. The product $bB$ survives by
Lemma~\ref{B:contraction}, whereas $aA$ has been contracted. This
gives the pairwise assertion after permuting the roles of the pairs.

Suppose $C45$ holds. Define two sets of four labels
\[
             U=\{B3,B5,C3,C6\},\qquad
             V=\{b4,b6,c4,c5\}.
\]
The set $U$ spans $bB,cC,A3$ by using $b35,c36,L$. The six points
$A,B,C,4,5,6$ give the four triples $ABC,A56,B46,C45$.
By Corollary~\ref{B:pencil}, the products
$A4,B5,C6$ are collinear. To see the required rectangle explicitly,
use the pairs $\{B,5\}$ and $\{C,6\}$. The other pair $\{A,4\}$
meets all four lines. Thus $U$ also spans $A4$, and $A3,A4$ give
$aA$. The set $V$ spans $bB,cC,A4$ by $B46,C45,L$. The four lines
$Abc,A56,b35,c36$ give the collinearity of $A3,b6,c5$ by the same
rectangle argument. Hence $V$ spans $A3$ and $aA$ as well.

In the union, $b4,c4$ yield $B4$ and $B3,C3$ yield $c3$. We obtain
the two full rows $B,c$ by their entries at $3,4,5$. They have
combined rank five, as seen from the monomial basis on $B,c,3$.
Therefore
\[
       \rk_Q\{aA,bB,cC,A3\}\le4+4-5=3.
\]
The product $A3$ is outside the span of the square of $L$, by the
monomial basis extending two points on $L$, one of them $A$, by $3$.
This proves the forward implication.

For the converse suppose $C45$ is independent, while the products
in \eqref{B:iff} have rank two. Start with
\[
                       aA,\quad A3,\quad bB,\quad B3,\quad45 .
\]
The first and third labels give $cC$. Using \eqref{B:five} and the
axis, we can continue with the implications
\[
 \begin{array}{lll}
 aA,A3\to A4 & bB,B3\to B5 & A3,B3\to C3\\
 C3,cC\to C6 & A4,45\to46 & B5,45\to56 .
 \end{array}
\]
Now $46,56,C6$ give the full row $6$ by the independence of $4,5,C$.
Then $A3,A4,A6$ span row $A$ and $B3,B5,B6$ span row $B$. Since
$A,B,6$ are independent, five labels span rank six. This contradiction
proves the converse.
\end{proof}

The proof does not exchange the two points of any pair by an
automorphism. This explains why the same argument covers repeated
points in one, two or all three pairs. When all three coincide within
their pairs, the rank test compares the squares of three distinct
points of a line. When only the first two coincide it is a test for
harmonic conjugacy.

\subsection{Coordinates, uniqueness and the classical interpretation}

For comparison place $L$ at infinity over a field. By affine
coordinates take $3=(0,0)$, $4=(1,0)$, $5=(0,1)$ and $6=(s,t)$.
Here $st(s+t-1)\ne0$. With $X,Y$ the directions of the axes,
the six directions of the joins in their paired order are
\[
\begin{array}{lll}
 a=X,& A=sX+(t-1)Y,\\
 b=Y,& B=(s-1)X+tY,\\
 c=sX+tY,& C=Y-X .
\end{array}
\]
In the symmetric algebra the identity is $cC=bB-aA$.
If $a=A$ and $b=B$ as points, then $s=t=1$. The diagonals give
$c=X+Y$ and $C=Y-X$. In characteristic two they coincide. In
characteristic different from two they are distinct and are harmonic
conjugates relative to $a,b$. We will use the terms \emph{harmonic}
and \emph{nonharmonic} for ordered quadruples of distinct points
according as their normalized fourth point does or does not have this
direction.

More generally, a line in the projective plane of binary quadratics
has an equation $\lambda(xu)+\mu(xv+yu)+\nu(yv)=0$ on products
$(xX+yY)(uX+vY)$. This is a symmetric bilinear relation on two
projective points. A nonsingular coefficient matrix determines one
partner of each point and symmetry makes the correspondence an
involution, allowing the identity. The coefficient matrix here is
nonsingular. In the displayed coordinates it annihilates $aA,bB$
if
\[
 s\lambda+(t-1)\mu=0,\qquad (s-1)\mu+t\nu=0,
\]
so its determinant is $\mu^2(1-s-t)/(st)\ne0$ for a nonzero
solution. This is the classical involution on the six intersections.
Theorem~\ref{B:involutiontest} uses only the incidences of the
given matroid. Figure~\ref{B:picture} illustrates the simplest
case with four distinct marks.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, line cap=round, font=\small]
  \draw[mrink,thick] (0,0) rectangle (2.3,2.3);
  \draw[teal,line width=1pt] (0,0)--(2.3,2.3)
           node[pos=.73,above left=-1pt,teal] {$c$};
  \draw[rust,line width=1pt,dashed] (2.3,0)--(0,2.3)
           node[pos=.23,above right=-1pt,rust] {$45$};
  \foreach \x/\y/\p/\q in {0/0/3/below left,2.3/0/4/below right,0/2.3/5/above left,2.3/2.3/6/above right}
      {\fill[mrink] (\x,\y) circle(1.8pt) node[\q] {$\p$};}
  \node at (1.15,-.25) {$a$};
  \node at (-.26,1.15) {$b$};
  \node at (1.15,2.56) {$A=a$};
  \node at (2.93,1.15) {$B=b$};
  \draw[mrink!40] (3.85,-.2)--(3.85,2.55);
  \node[anchor=west] at (4.32,2.24) {$a=X,\quad b=Y,\quad c=X+Y$};
  \node[anchor=west] at (4.32,1.62) {$C=uX+vY$};
  \node[anchor=west] at (4.32,.84) {$cC=uX^2+{\color{rust}(u+v)}XY+vY^2$};
  \node[anchor=west] at (4.32,.04) {$C45\text{ collinear}\ \Longleftrightarrow\ {\color{rust}u+v=0}$};
\end{tikzpicture}
\caption{The four-mark case over $\QQ$. The axis is at infinity
and the four off-axis points form the unit square. The dashed join
has direction $Y-X$. Its coincidence with the mark $C$ is detected
by the mixed coefficient of $cC$. Theorem~\ref{B:involutiontest}
recovers the same test using only ranks.}
\label{B:picture}
\end{figure}

\begin{corollary}[Uniqueness on a partial configuration]\label{B:unique}
Fix $a,A,b,B,c$ on $L$ with the distinctness assumptions above.
Among labels $C$ on $L$ satisfying those assumptions, at most one
can complete an instance of \eqref{B:five} with $C45$ in a matroid
admitting a square. The four points off $L$ can be different in
different instances.
\end{corollary}
\begin{proof}
If both $C$ and $C'$ were available, $cC,cC'$ would span the
$c$-multiples on $L$. By Theorem~\ref{B:involutiontest} that line in
the square would contain $aA$, contrary to contraction of row $c$.
\end{proof}

\begin{corollary}[Three equal pairs]\label{B:characteristic}
Take \eqref{B:five} with $a=A,b=B,c=C$ and no further points.
Two such configurations sharing exactly the axis $a,b,c$, one
with the final incidence and one without it, cannot coexist in a
matroid with a square.
\end{corollary}
\begin{proof}
The same three products would have both rank two and rank three in
the restriction of the square to the axis.
\end{proof}

\subsection{An explicit commutator calculation}

The rank-two test also compares two disjoint rectangles of a group
table. This comparison illustrates how a commutation rule appears
without using subtraction in a coefficient ring. Take an axis with
two vertices $U,V$ and labels $d_g$ indexed by $g$ in a group.
Off the axis take points $P_i$ on one line through $U$ and $R_j$ on
one through $V$, with the two lines meeting away from the labelled
points. The transversal rule is
\[
                         P_i R_j d_{ij}.
\]
Thus for the off-axis quadruple $P_i,P_k,R_h,R_l$ the first two
intersections are $U,V$. The other four are
\[
      b=ih,\quad B=kl,\quad c=il,\quad C=kh .
\]
Letters on the right denote group indices. We get $C=Bc^{-1}b$.
If a second quadruple interchanges the prescribed values $b,B$ but
keeps $c$, its last value is $C'=bc^{-1}B$. Whenever the pairs
obey the cross-pair distinctness hypotheses,
Corollary~\ref{B:unique} gives
\begin{equation}\label{B:commute}
                         Bc^{-1}b=bc^{-1}B .
\end{equation}
This test only uses the two rectangles, the axis, and their incidences.

For example let $c=1$, and let $b,B$ be distinct nonidentity
elements. Take $i=l=1,h=b,k=B$ and exchange $b,B$ in the second
choice. The last labels are $Bb$ and $bB$, each distinct from
$b,B$ by cancellation. Thus the square forces commutation.
The six-entry implication for a full group table
\cite[Lemma~3.2]{Latin} uses no vertices at all. The interest of \eqref{B:commute} is
that the two off-axis constructions may be in different parts of
the matroid and need share only the relevant axis data.

\subsection{Transport by perspectivity}

Let $L,L'$ be lines, and $o$ a point off both. A list of correspondences
$p_i\in L$, $p'_i\in L'$ is a perspectivity with centre $o$ if
$o,p_i,p'_i$ are collinear for each $i$. Assume the two lists have
distinct points within each list. A shared point may correspond to itself,
in which case the collinearity is automatic.

\begin{proposition}[Transport of restrictions]\label{B:transport}
In every degree $d$ admitting a witness, the correspondence
$p_i\mapsto p'_i$ identifies the restrictions to all monomials of
degree $d$ supported on these lists. The statement remains true for
any composition of such correspondences on its domain of definition.
\end{proposition}
\begin{proof}
In $Q_d$ contract the multiples of $o$. On $\Bpow{d}{L}$ no rank
changes, since a basis of $L$ together with $o$ gives a monomial
basis separating the $o$-multiples from the monomials on $L$. The
same holds for $L'$. In $M/o$ corresponding points are parallel or equal.
Hence in the induced degree-$d$ power corresponding monomials are
parallel, by substitution one factor at a time. All subset ranks
agree. Composition preserves equality of ranks.
\end{proof}

In particular a sequence of perspectivities can compare the two
sides of \eqref{B:iff} in configurations with no points in common.
Only ranks on the marked lists need be transported. No preselected
coordinates or chosen representations of the intermediate lines
are needed.

\begin{remark}
The existence of a power of a rank-two matroid alone does not fix
the rank of the three indicated products. Four distinct points on a
line can be represented by $X,Y,X+Y,X-Y$ or by $X,Y,X+Y,X+2Y$
over $\QQ$. Their respective triples of products
$X^2,Y^2,(X+Y)(X-Y)$ and $X^2,Y^2,(X+Y)(X+2Y)$ have different ranks.
The off-axis incidences determine which choice can extend.
\end{remark}

\section{Rank-three excluded minors at every admissible size}
\label{B:allsize}

\subsection{Proof strategy and the lower bound}
The lower bound on the size follows from Fournier's result
as recorded in \cite[Proposition~6.4.10 and the following
paragraph]{Oxley}. Every rank-three matroid on at most
eight points is representable over some field. A matroid of
rank at most two is representable over $\QQ$ by taking distinct
directions for its parallel classes and zero columns for loops.
In the simple examples below only the single-element deletions
need a representation check. Any proper minor involving a
contraction of a nonloop has rank at most two, and further
deletions preserve representability. The elementary implications
in Section~\ref{B:conventions} give all the simultaneous
exclusions. We construct two end configurations, one forcing
rank two and the other rank three on corresponding triples of
products. Joining them by a sequence of perspectivities gives
all but four of the required sizes.

\subsection{Blocks on a marked line}

An axis is a line with an ordered list of distinct marks. For
$q=4,5,6$ choose one of the following conventions for the six places
in Theorem~\ref{B:involutiontest} as in the table below.
\[
\begin{array}{ccl}
 q & \text{equalities imposed}&\text{ordered marks}\\ \midrule
 4 & a=A,\ b=B & a,b,c,C\\
 5 & a=A & a,b,B,c,C\\
 6 & \text{none} & a,A,b,B,c,C.
\end{array}
\]
All other marks are distinct. An end block has the axis and four
private points $3,4,5,6$, the five lines in \eqref{B:five}, and either
the line $C45$ (positive end) or the independence of $C45$ (negative
end). Every unspecified triple apart from triples on the axis is
independent. These line lists define simple rank-three matroids by
the pair-intersection check.

We record three elementary facts about rational realizations. A
configuration on one line is considered up to a projective change
of coordinate. A projectivity of two rational lines extends to a
projectivity of their planes by extending a linear isomorphism of
two-dimensional subspaces to a basis.

\begin{lemma}[Freedom at an end]\label{B:freedom}
For each $q$ there are rational positive and negative axis lists
realizing the respective ends. Given any specified mark $i$, these
lists can be chosen equal at every mark except $i$. If a private
point is deleted at either end, the remaining block can be realized
with any prescribed distinct rational marks on its axis.
\end{lemma}
\begin{proof}
Put the axis at infinity and use the coordinates in
Section~\ref{B:involution}. The choices
\[
       (s,t)=(1,1),\quad(3,1),\quad(2,3)
\]
give positive lists for $q=4,5,6$ respectively, with exactly the
required equalities and no three private points on a line.

To change the truth value by moving only mark $i$, consider the
three products in the binary quadratic space. If $i$ occurs once,
the line joining the other two products cannot contain the entire
line of products divisible by the partner of $i$. Neither of the
other two products is divisible by this partner. Thus at most one
choice of $i$ gives dependence. If $i$ occurs twice in one pair, the
squares trace a conic spanning the whole plane over $\QQ$. Substitution
into the equation of the line gives a nonzero polynomial of degree
at most two in an affine parameter. We can therefore move $i$ so
that the three products are independent, avoiding all repeated marks.

We still need a realization of the negative end for the varied
list. Normalize $a,b$ to the coordinate directions and use
$3=(0,0)$. The lines of prescribed directions $c$ through $3$ and
$B$ through $4=(1,0)$ determine $6$. They are not parallel and
$6$ is neither $3$ nor $4$. The line of direction $A$ through $6$
meets the line of direction $b$ through $3$ in $5$. It misses $3$
because $A\ne c$, and $5\ne6$ because $c\ne b$. The directions of
the three joins at each of $3$ and $6$ are distinct. This checks
all four triples of private points. The line $45$ misses the marks
$a,A,b,B$ by these same independence checks. It misses $C$ by
Theorem~\ref{B:involutiontest} applied to the represented square.
There is one more possible unintended incidence, namely $c45$.
The independence of $aA,bB,cC$ alone need not exclude it. We now
specify how to avoid it in the single-mark variation above.

For the original positive list $45$ has direction $C\ne c$.
All intersections in the preceding construction are rational
functions of the moving mark, defined at the original value. The
determinant testing $c45$ is nonzero at that value. It can vanish
at only finitely many values unless identically zero, which it is
not. Avoid these values as well. This proves the asserted existence
of the two lists using the same remaining marks.

Finally after deletion of a private point the three survivors form
a triangle. Its three prescribed directions, when all are specified,
are distinct since equal marks can occur only on opposite joins.
Any three distinct directions occur on a triangle. Draw two rays
of the first two directions from a point, take a nonzero point on
one and draw the third direction back to the other. When one
direction is unspecified choose it off the whole finite mark list.
This proves the last assertion.
\end{proof}

\begin{remark}\label{B:avoid}
Only generic negative lists obtained in Lemma~\ref{B:freedom} will
be used. The possible extra line $c45$ explains why replacing the
existence assertion by a claim about every independent axis list
would require another condition.
\end{remark}

\subsection{Joining along axes}

A link consists of two successive $q$-point axes and a new centre
$o$ off both. There are two choices. In an ordinary link the axes are
disjoint as labelled sets. In a link with a shared mark, the same
specified index on the two axes is a single point. For each distinct
corresponding pair draw the line through it and $o$. There are no
other prescribed triples in the link except those within an axis.
When there is a shared mark, the correspondence at it is the identity.
The proof of Proposition~\ref{B:transport} permits this case since the
two copies of its label already coincide.

\begin{lemma}[Realizing a link]\label{B:link}
Suppose a projectivity of the prescribed rational axis lists matches
all indices present on both axes. A link with its centre present can
be realized with these axis lists, including after deletion of any
one mark on either side. This holds also if the shared mark has been
deleted from both sides. With the centre deleted, arbitrary lists
are possible, subject only to any prescribed identification of a
shared mark.
\end{lemma}
\begin{proof}
For lists with an unmatched index one must also avoid mapping a
surviving mark to an unintended surviving mark. With at most one
unmatched index and all common indices matched, injectivity gives
this automatically. Send the shared point and its image to infinity
in the line coordinates when the shared point is present. Otherwise
choose a rational point and its image avoiding both finite lists
and send them to infinity. The projectivity becomes affine between
the two coordinate lines. Put them at heights zero and one in an
affine plane. Rescale the second coordinate list along its line so
the formula is $t\mapsto\alpha t+\beta$ with $\alpha\ne0,1$.
All corresponding joins pass through the finite point
\[
                   \left(\frac{\beta}{1-\alpha},
                                  \frac{1}{1-\alpha}\right).
\]
A ray through the centre intersects each axis once, so no unintended
pair of marks is joined through it. The axes meet at their common
point at infinity, marked exactly when prescribed. With the centre
absent the two lists may be put on the two lines independently.
\end{proof}

\begin{lemma}[Gluing]\label{B:glue}
Two finite rational configurations meeting in a common marked axis
with matching projective coordinates, all other points being off
that axis, can be joined without any extra
triple involving private points from both sides. The same holds over
any infinite field.
\end{lemma}
\begin{proof}
Put the common axis at infinity and align its marks by a projectivity.
Translate the second affine configuration by a variable vector.
Distinctness from any fixed point excludes at most one translation.
A forbidden collinearity of two private points on one side with a
private point on the other excludes a line of translations. A
forbidden joining direction between two private points from opposite
sides also excludes a line. Finitely many points and lines cannot
cover the affine plane over an infinite field, for instance by
intersecting them with a line of a different direction. All
within-side incidences and all points at infinity stay fixed.
\end{proof}

\subsection{A family with adjustable size}

Take $k+1$ successive axes and $k$ links, $h$ of them with a shared
mark, $0\le h\le k$. In every shared link use the same index, say
the first. Identify the positive end with the first axis and the
negative end with the last. For $k=0$ both ends use the same axis.
All private points and centres are separate. In the union the
prescribed lines are the axes and all the specified off-axis lines
of the blocks. No other triples are declared dependent. Denote
the resulting configuration by $D(q,k,h)$, with a choice of the
$h$ link positions understood.

\begin{proposition}\label{B:chain}
The matroid $D(q,k,h)$ is simple of rank three, has no ordinary
square and has every proper minor representable over $\QQ$. Its size is
\begin{equation}\label{B:count}
                q+8+(q+1)k-h.
\end{equation}
\end{proposition}
\begin{proof}
At each joining step the new block meets the previous union only on
the axis used for gluing. Any two of its marks lie only on that axis
within each incident block. Thus distinct prescribed lines have at
most one point in common, even through a run of links sharing their
first mark. This verifies the matroid assertion. The first axis costs
$q$ points, each end four, and each link adds a centre and either $q$
or $q-1$ marks. This gives \eqref{B:count}.

In a square the marked products of the positive end have rank two.
Proposition~\ref{B:transport} propagates this rank through every
link, whereas the negative end requires rank three. This also applies
when $k=0$.

Consider deletion of a private point at an end. Choose a rational
list for the intact opposite end and use copies throughout the
chain. The damaged end is possible by Lemma~\ref{B:freedom}. If a
centre is deleted, use a positive list on all axes to its left and
a negative list on all axes to its right. Lemma~\ref{B:link} allows
the break.

Finally, deletion of an axis mark removes index $i$ on a consecutive
interval of axes, possibly just one. Choose the two complete lists
of Lemma~\ref{B:freedom} differing only in index $i$. Use the
positive one before the interval and the negative one after it.
On the interval use the common shortened list. If an end is in the
interval take its intact realization and delete the mark. Every
boundary link matches its surviving indices, and any remaining
shared point is matched. Lemma~\ref{B:link} realizes all links.
In all cases apply Lemma~\ref{B:glue} successively from left to right.
This realizes exactly the prescribed deletion. The argument on
contractions at the start of this section finishes the proof.
\end{proof}

Taking $k=0$ gives $12,13,14$. For $k=1$ the three choices of $q$
give $16,17$, then $18,19$, then $20,21$. For $k=2$ they give
$20$ through $22$, $23$ through $25$, and $26$ through $28$.
For $q=4$ alone the intervals $[12+4k,12+5k]$ leave no gaps from
$k=3$ onwards, since $12+4(k+1)\le13+5k$ there. It remains to
handle fifteen points and the three smallest sizes.

\subsection{Fifteen points by reusing a centre}
\label{B:fifteen}

For this construction write $d=C$ in the four-mark convention.
Take a negative end on $a,b,c,d$, a positive end on $a',b',c',d$,
and use the negative private point $4$ itself as centre. Enlarge
the two lines $a34,b46$ by $a',b'$ respectively and add $c4c'$.
The unprimed part and the second axis therefore have the following
complete list of lines of size at least three.
\begin{equation}\label{B:fifteenlines}
 abcd,\quad a'b'c'd,\quad a34a',\quad b46b',\quad
 a56,\quad b35,\quad c36,\quad c4c'.
\end{equation}
The four positive private points carry their usual six joins.
These lines intersect pairwise in at most one point. There are
$7+4+4=15$ points. The two ranks disagree by
Theorem~\ref{B:involutiontest}, while projection through $4$ would
identify them by Proposition~\ref{B:transport}. No square exists.

Here the choice of the shared mark matters. Using $d$ means that
deleting the forbidden direction also removes its mark on the
positive side. We check every deletion explicitly.

Use the first axis as the line at infinity and give
$a,b,c,d$ the directions
\[
                   (1,0),\quad (0,1),\quad (-1,1),\quad (\kappa,1).
\]
The regular coordinates for the negative private points are
\[
  4=(0,0),\qquad 3=(1,0),\qquad 6=(0,1),\qquad 5=(1,1).
\]
Use a second axis $x-\kappa y=T$ with
\begin{equation}\label{B:secondaxis}
       a'=(T,0),\qquad b'=(0,-T/\kappa),\qquad
       c'=(T/(1+\kappa),-T/(1+\kappa)).
\end{equation}
In these coordinates the axis has $d$ at infinity. Its four points
are harmonic in the required order exactly when $c'$ is the midpoint
of $a',b'$, which holds for $\kappa=1$. The regular negative points
give the forbidden collinearity $d45$ for this same value, so a
deletion must remove or change one of these constraints.

In the table omit the deleted point, keep all unmentioned coordinates
as just given and take $T=101$. A positive private point is any of
the four points of the positive end off its axis.
\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
Removed & $\kappa$ & Changes to the retained points\\
\midrule
positive private point &2& none\\
$a',b',c'$ or $d$ (one) &2& none\\
$3$ or $b$ &1& $5=(3,1)$\\
$6$ or $a$ &1& $5=(1,3)$\\
$5$ &1& none\\
$c$ &1& $6=(0,2),\ 5=(1,2)$\\
$4$ &2& $c'=(a'+b')/2$\\
\bottomrule
\end{tabular}
\end{center}

We give details for checking the list. Among the private points on
the negative side, horizontal and vertical joins realize the surviving
$a,b$ lines. The join $36$ has slope $-1$ whenever it is required.
In the changed rectangles the slope of $45$, when present, is $2$, $3$
or $1/3$ with $\kappa=1$. In the regular negative rectangle it is
$1$ with $\kappa=2$, except in the row deleting $5$. Directly the
unchanged joins through $(0,0)$ in directions $a,b,c$ contain
exactly the points shown in \eqref{B:fifteenlines}. This continues
to hold for their surviving affine points even if an ideal point
is deleted. When $4$ is deleted, $c'$ is moved to a point on a ray
of slope $-1/2$, and the joins from $c'$ to the remaining private
points are in none of the four marked directions.

For a uniform check of the last claims, no private point lies on
$x-\kappa y=T$. For any point $P'$ of \eqref{B:secondaxis}, including
the midpoint replacement, a coincidence of a join from $P'$ to a
private point $P$ with a prescribed direction $v$ requires
\[
           T\det(P'/T,v)=\det(P,v).
\]
The right side has absolute value at most twelve with the indicated
integer direction vectors. A nonzero determinant on the left before
multiplication by $T$ has absolute value at least $1/4$. Thus the
only joins in these directions come from proportional vectors at the
origin, as checked above. Every line through two surviving private
points also has a direction among the axes, the slope $-1$ or one
of $1,2,1/2,-2,3,1/3$. Using primitive integer vectors for these directions
gives the same bounds and shows that a primed point lies on such
a join only on the two prescribed coordinate lines. In the midpoint
case $4$ is absent and no surviving private point lies on its ray.
This checks all mixed triples.

In the first row of the table the damaged positive end is possible
with the given marks by Lemma~\ref{B:freedom}. In the second row
three surviving marks can be matched to any ordered triple by a
projectivity, so take a positive end and delete the indicated mark.
In every further row the four primed marks including $d$ are harmonic.
A projectivity matches them to the standard positive list. Glue this
last block by Lemma~\ref{B:glue}. We have proved rational
representability after every deletion.

\subsection{The sizes nine, ten and eleven}

\subsubsection{Nine points}
Consider the following eight triples on $0,\ldots,8$.
\[
           012,\ 345,\ 156,\ 246,\ 057,\ 237,\ 048,\ 138 .
\]
Include also any sublist of $036,147,258$. The lines meet
pairwise in at most one point. Each choice gives a simple
rank-three matroid in which $678$ is a basis. The case of no
additional triple is the non-Pappus matroid. We spell out the
certificate of \cite[Proposition~5.2]{Sprev} to show that its
rank bounds persist for every sublist.

In a hypothetical square put
\[
\begin{aligned}
 Z&=\{00,15,24,36,78\},\\
 S&=\{00,05,15,23,34\},\qquad S'=\{00,04,24,13,35\}.
\end{aligned}
\]
Successive closure steps within rows give the following two
calculations. Read each column downwards.
\[
\begin{array}{c|c}
\text{From }S&\text{From }Z\cup\{01\}\\ \midrule
05,15\to25 & 00,01\to02\\
00,05\to07 & 01,15\to17\\
23,25\to24 & 02,24\to28\\
23,34\to36 & 17,78\to37\\
24,34\to47 & 28,78\to38\\
07,47\to78 &
\end{array}
\]
The first calculation puts $Z$ in the closure of $S$.
The permutation $(1\,2)(4\,5)(7\,8)$ preserves the eight
required lines and $Z$ and maps $S$ to $S'$. Applying it
to the first calculation puts $Z$ in the closure of $S'$,
regardless of whether the additional lines are preserved.

The union $S\cup S'$ spans rows $0,1$, by $00,05,04$ and
then $01,15,13$, and contains $34$. For any two distinct
rows $i,j$ and a pair $uv$ with both letters off the line
$ij$, those rows and $uv$ span the square. Indeed $ui,uj,uv$
give row $u$, and the three rows are indexed by a basis.
Hence $S\cup S'$ spans the square, giving
$\rk Z\le5+5-6=4$ by submodularity on the two closures.
On the other hand the second calculation gives row $3$ by
$36,37,38$. In particular we obtain $23$. The labels
$02,24,23$ now give row $2$ and the extra label $00$
completes the span. Thus $\rk Z\ge5$. All independence
checks used in these steps, namely $045,153,678,043$ and
the off-line conditions for $34$ and $00$, remain valid
with the optional triples. The contradiction excludes a
square. Every deletion is field-representable by the
eight-point bound. Choosing respectively zero, one, two
or three optional lines gives at least four nonisomorphic
examples by counting lines.

\subsubsection{Ten points}
Use the three supporting lines $A_0A_1A_2$, $zB_0B_1B_2$,
$zC_0C_1C_2$ and exactly the transversal triples
\begin{equation}\label{B:tenlines}
 A_0B_0C_0,\qquad A_0B_iC_i,\quad A_iB_0C_i,\quad A_iB_iC_0
                  \quad(i=1,2).
\end{equation}
These lists again meet the pair-intersection condition.
We give a degree-two proof of the obstruction, a special case
of the intersecting-subsquares criterion in \cite[Theorem~3.4]{Latin}.
In a square, Corollary~\ref{B:pencil} applied to rows
$A_0,A_i$ and columns $B_0,B_i$ places $A_0A_i$ in the span
of $B_0B_i,C_0C_i$ for each $i=1,2$. Contract all multiples
of $z$. Extend $A_0,A_1$ by $z$ to
a basis. The $z$-multiples and the square on the $A$ line are
spanned by disjoint parts of the monomial basis, so the latter
retains all its subset ranks. In $M/z$ the $B$ and
$C$ lists collapse to two distinct points $b,c$ up to
parallelism. Neither is parallel to $A_0$.
Thus in the contracted square the independent pair
$A_0A_1,A_0A_2$ spans the line of $b^2,c^2$. But the
$A_0$-multiples on this rank-two contraction form a hyperplane
missing both $b^2$ and $c^2$ by Lemma~\ref{B:hyperplane}.
This contradiction rules out a square.

Delete $z$ and use \eqref{B:add} on the labels $0,1,u$ in
$\FF_2(u)$. The only missing nontrivial sums are $1+u$ and
$u+1$, as required.

For deletions of side points use \eqref{B:mul} over $\QQ(t_1,t_2)$,
writing the scalar equation symmetrically as $uvw=1$ by inverting
the scalar on the third side. The table of incidences is symmetric
among the three sides in this notation. Although $z$ distinguishes
two sides, a valid scalar assignment always allows the specified
vertex on those two sides. If a nonzero index is deleted, give the
three points of index zero scalar $1$, and the intact nonzero index
scalar $-1$ on all three sides. Give the two points left at the
damaged index $t_1$ and $t_1^{-1}$. The exponents and signs give
precisely the surviving triples. If a point of index zero is deleted,
give the other two zero points scalar $1$. On the side with the
deletion assign $t_i$ to index $i$ and on each other side assign
$t_i^{-1}$ to that index. Again the rule $uvw=1$ gives exactly
the specified incidences. This proves minimality.

\subsubsection{Eleven points}

Use the two ends of Corollary~\ref{B:characteristic}, sharing the
three points $a,b,c$ and no others, with no further mixed triples.
The positive end is the Fano plane and the negative one relaxes its
line $c45$. They cannot have a common square. For the positive
block one can see the seven points as the nonzero vectors of
$\FF_2^3$. Indeed use the unit square in the affine part and its
three directions at infinity. The group of invertible linear maps is
transitive on these seven points.

Delete a positive private point or a shared point. The damaged Fano
plane is representable in characteristic zero since, after relabelling,
it is the deletion of $c$ and agrees with that deletion of the
negative block. The latter block itself is the unit square with
only the directions $(1,0),(0,1),(1,1)$ marked in characteristic
zero, with labels $3=(0,0),4=(1,0),5=(0,1),6=(1,1)$.
Match the two or three remaining common marks by a projectivity.
For a shared deletion the missing point on the Fano side could in
principle leave an extra private point on the common line. The
rank of each triple formed by the two remaining marks and a
private point is still three by restriction, so this cannot occur.

For a negative private deletion take the intact Fano plane over
$\FF_2(t)$ and realize the damaged negative end by the triangle
argument of Lemma~\ref{B:freedom}. Its three sides have distinct
prescribed directions or one free direction, even with three pairs
of coincident marks because opposite joins cannot both survive.
Apply Lemma~\ref{B:glue} over the chosen infinite field in all cases.
This proves minimality and completes the proof of Theorem~\ref{B:spectrum}.

\subsection{Consequences for local detection}

An immediate consequence is that within simple rank three no finite
list of forbidden minors characterizes any class in
Theorem~\ref{B:spectrum}. For any bound $s$, a sufficiently long
chain even has the following property. Each restriction on at most
$s$ points is rationally representable and thus supports an entire
infinite sequence of ordinary powers. The matroid itself fails
already at its first nontrivial degree. A locality criterion that
forgets the consistency of the powers on overlaps therefore loses
information even if it tests arbitrarily high degrees on the small
pieces.

This conclusion concerns the number of points required by a minor
test. It supplies no lower bound on the first missing degree as a
function of the number of points. All these examples have first
missing degree two.

\section{A complete test for partial multiplication with two rows}
\label{B:tworows}

\subsection{From a table to an alternating graph}

The example of \eqref{B:tenlines} uses two overlapping
two-by-two tables. We now allow arbitrary column and symbol
sets, keep two rows, and mark all three vertices. This produces
another route to an obstruction in a specified degree. The
invariant to be compared will be an equality of two pure powers
in a quotient of the power on one side.

Keep all three vertices $x,y,z$ of a triangle, two distinct interior
points $a,b$ on $xy$, a finite set $\mathcal B$ of interior points on
$yz$ and a finite set $\mathcal C$ on $xz$. An interior point here is
a point other than the two endpoints. In addition to these supporting
lines specify triples $aBC$ or $bBC$ with $B\in\mathcal B$ and
$C\in\mathcal C$. The bipartite graph of these triples has the two
lists as its parts and edge colours $a,b$. Require the graph to be
simple and each colour to be a matching. All unspecified triples off
the supporting lines are independent. Denote the matroid by $M(\Gamma)$.

Connected components of $\Gamma$ are isolated vertices, alternating
paths and alternating even cycles. We include isolated vertices among
the paths and measure a component by its number of vertices.

\begin{theorem}[Two rows]\label{B:twotest}
When $\Gamma$ has no cycle, $M(\Gamma)$ is rationally representable.
Otherwise let $2m$ be the size of a shortest cycle. The following
are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $M(\Gamma)$ admits an ordinary power of degree $m+1$.
\item Every cycle has $2m$ vertices and every path has at most
$2m-1$ vertices.
\item $M(\Gamma)$ is representable over a field.
\item $M(\Gamma)$ has ordinary powers in all degrees.
\end{enumerate}
\end{theorem}

For the easy direction, in \eqref{B:mul} assign $a$ the scalar $1$
and $b$ a primitive $m$th root $\omega$ of unity. A connected
component can use a scalar coset
\[
        B_i:\lambda\omega^i,\qquad C_i:\lambda\omega^i,
          \qquad i\in\ZZ/m\ZZ .
\]
The $a$ edges are $B_iC_i$, and the $b$ edges are $B_iC_{i+1}$.
This is an induced $2m$-cycle, and proper contiguous segments
give exactly the paths allowed in (b), with either choice of first
colour and part. Choose separate cosets for different components,
possible over $\CC$. If there are no cycles take $\omega=2$ with
indices in $\ZZ$ and distinct odd primes as the coset representatives
over $\QQ$. Consequently (b) implies (c), which implies (d) and (a).

The finite obstruction uses the symmetric powers of the line $xy$
as well as those of the entire triangle. The key comparison is between
the endpoints $x^k,y^k$ in a rank-two contraction. An open path
forces distinct endpoints and a cycle of the corresponding length
forces coincidence.

\subsection{Binary products and layers}

Write $L=\Bflat{x,y}$. In the restriction of $Q_k$ to $\Bpow{k}{L}$
define
\[
 V_a(k)=a\Bpow{k-1}{L},\qquad
 V_b(k)=b\Bpow{k-1}{L},\qquad
 W(k)=ab\Bpow{k-2}{L}.
\]
A zero-degree factor is the unit monomial, and $W(1)$ is empty.
The first two sets have rank $k$, their union has rank $k+1$ and
$W(k)$ has rank $k-1$, by the basis $a,b$ of $L$. In the rank-two
contraction by $W(k)$ say that the \emph{endpoint equality in degree
$k$} holds if $x^k$ and $y^k$ are parallel. Both survive since
neither has a factor $a$ or $b$, by Lemma~\ref{B:hyperplane} for
the rank-two restriction. The condition is
\begin{equation}\label{B:endpoint}
          \rk\bigl(W(k)\cup\{x^k,y^k\}\bigr)=k .
\end{equation}

For use in different degrees we record a basis observation. In
$Q_d$ the sets
\[
                   z^{d-j}\Bpow{j}{L},\qquad 0\le j\le d
\]
are spanned by disjoint parts of the monomial basis on $x,y,z$.
Consequently their ranks add on arbitrary subfamilies taken inside
these parts' closures. Indeed choose a basis inside each subfamily
and extend it to a basis of the corresponding part's closure. The
union spans the full monomial basis and has its size, so it is
independent. In particular contracting the other parts preserves the
entire restriction on one part. We refer to the part with $j$ factors
on $L$ as layer $j$.

\subsection{What an open path forces}

\begin{lemma}[Path test]\label{B:path}
Suppose there is an alternating segment
\begin{equation}\label{B:pathdiagram}
 B_0\xrightarrow{b} C_1\xrightarrow{a} B_1
 \xrightarrow{b}\cdots\xrightarrow{a} B_{k-1}
 \xrightarrow{b} C_k
\end{equation}
on $2k$ distinct vertices, where the arrows denote coloured edges
without a preferred orientation. If degree $k+1$ exists and
\eqref{B:endpoint} holds in its truncation, then $aB_0C_k$ is a
line. For $k=1$ the equality is impossible.
\end{lemma}

\begin{proof}
The degree-one equality would identify $x$ and $y$. Let $k\ge2$.
In $Q_{k+1}$ contract the set
\[
                   D=b\Bpow{k}{L}\ \cup\ za\Bpow{k-1}{L}.
\]
Its two pieces are hyperplanes within layers $k+1$ and $k$,
respectively. For $P_i=x^iy^{k-i}$, $0\le i\le k$, the pair
$P_i y,P_i z$ remains independent. Its two members lie in the
different layers and avoid the corresponding hyperplanes by
Lemma~\ref{B:hyperplane}. The same holds for $P_i x,P_i z$.
In particular $P_i B$ and $P_i C$ are nonloops for all side labels
$B,C$, since their containing lines on these independent pairs
retain rank two.

Modulo $D$, every $b$ edge in \eqref{B:pathdiagram} gives
\[
                  P_iB_i\ \parallel\ P_i C_{i+1}
                         \qquad(0\le i<k).
\]
For each intervening $a$ edge the quadrangle on
$x,y,z,a,B_{i+1},C_{i+1}$ gives the rank-two triple
\[
                yC_{i+1},\quad xB_{i+1},\quad za
\]
by Corollary~\ref{B:pencil}. Multiply it by
$x^iy^{k-i-1}$, using the witness axiom, to obtain
\[
                  P_iC_{i+1}\ \parallel\ P_{i+1}B_{i+1}
                         \qquad(0\le i<k-1)
\]
in the contraction. Thus $y^k B_0$ and $x^{k-1}y C_k$ are parallel.

Multiplying \eqref{B:endpoint} by $B_0$ gives
$x^kB_0\in\Bflat{y^kB_0,W(k)B_0}$. Every element of $W(k)B_0$
is spanned by $D$, by replacing $B_0$ with $y,z$ in turn. Hence
$x^kB_0$ and $x^{k-1}yC_k$ are parallel modulo $D$.

For the converse incidence step put
\[
          S=x^{k-1}\{xy,xz,yz\},\qquad t=x^{k-1}za .
\]
The set $S$ has rank three, and it has rank two modulo $D$. Indeed
$x^ky$ survives in layer $k+1$, and $x^kz,x^{k-1}yz$ are nonloops
in the remaining rank one of layer $k$. Also $t\in D\cap\Bflat S$.
Thus on the closure of $S$ contracting $D$ has exactly the effect
of contracting $t$. In the contraction by $t$, the rank of $S$ is
already two and contraction of the rest of $D$ preserves it, hence
preserves all its subset ranks and those in its closure. We conclude
in degree two that
\[
                       \rk\{xB_0,yC_k,za\}\le2 .
\]
Here we used the multiplier $x^{k-1}$ to identify the restriction.
The first two products are independent, lying on the two distinct
lines $xy,xz$ and $xy,yz$ in the square, each away from $xy$.
Apply Lemma~\ref{B:hyperplane} to the line through $B_0,C_k$. Its
hyperplane contains $xB_0,yC_k$ and hence $za$. That line misses $z$,
so it must contain $a$.
\end{proof}

The argument gives more than a collision of vertices. A segment
with all $2k$ vertices distinct and just one absent closing edge is
already detected. This endpoint case is needed for the exact bound
on path sizes.

\subsection{What a cycle forces}

Fix a $2m$-cycle with edges $aB_iC_i,bB_iC_{i+1}$ for $i$ modulo
$m$, and put $P=\prod_i B_i$, $R=\prod_i C_i$ in $Q_m$.
We record the effect of the entire cycle on every layer.

\begin{lemma}[Layer test]\label{B:layer}
Suppose $Q_m$ exists. If \eqref{B:endpoint} fails for some
$1\le k\le m$, then $P$ is in the span of the monomial basis on
$y,z$ with $y^kz^{m-k}$ omitted. The corresponding assertion for
$R$ omits $x^kz^{m-k}$ on $x,z$.
\end{lemma}
\begin{proof}
Contract all the coordinate layers except layers $0,k$. Write
$Z=z^m$ and abbreviate the multiples of $z^{m-k}$ in layer $k$
by their binary parts. In this notation the surviving basis consists
of $Z$ and $x^iy^{k-i}$, $0\le i\le k$. In the contraction
\[
              P\in\Bflat{Z,y^k},\qquad R\in\Bflat{Z,x^k}.
\]
Neither is spanned by layer $k$. The hyperplane $H_m(L)$ contains
the contracted layers and layer $k$, and misses both products.

All degree-$m$ multiples of $a$ have image spanned by $V_a(k)$.
Indeed expand the remaining factors on $x,y,z$ and only layer $k$
can survive. Modulo those multiples, $P,R$ are parallel since
$aB_iC_i$ holds for every $i$. The parallelism persists in the
present calculation because the products avoid $H_m(L)$. The same
is true for $b$ by the cyclic permutation. Therefore
\[
  P,R\in\Bflat{V_a(k),P}\cap\Bflat{V_b(k),P}.
\]
Each flat has rank $k+1$, their union has rank $k+2$, and they
both contain $W(k)$. Submodularity gives
\[
                        \rk(W(k)\cup\{P,R\})\le k .
\]
Since $P,R$ are outside layer $k$, they are parallel modulo $W(k)$.

If $P$ is parallel to $Z$ then $R$ is as well. Otherwise $Z,R$
would recover $x^k$ in the closure of $W(k),Z$, impossible since
$x^k$ survives modulo $W(k)$ in the separate layer. The reverse
implication is identical. If neither is parallel to $Z$, then
$W(k),P,Z$ span $x^k,y^k,Z$, together with $W(k)$, in rank at most
$k+1$. Removing the separate layer $Z$ gives \eqref{B:endpoint}.
Hence failure of that equality forces both products parallel to
$Z$ in the contraction.

Returning to the original power, $P$ is in the span of the coordinate
basis with $y^kz^{m-k}$ omitted. It is also in the span of the
$y,z$ basis. For subsets of an independent set the intersection of
their closures is the closure of their intersection, by submodularity
and independence. This gives the required smaller span. The argument
for $R$ is the same.
\end{proof}

\begin{theorem}[Cycle products]\label{B:cycle}
In degree $m$ a $2m$-cycle forces the endpoint equality
\eqref{B:endpoint} for $k=m$ and its failure for $1\le k<m$.
Moreover
\begin{equation}\label{B:binomial}
       \prod_i B_i\in\Bflat{y^m,z^m},\qquad
       \prod_i C_i\in\Bflat{x^m,z^m}.
\end{equation}
\end{theorem}
\begin{proof}
For $k=m$, failure of the equality would omit $y^m$ in the span of
$P$, contrary to Lemma~\ref{B:hyperplane} for the point $z$ in
the rank-two restriction to the $yz$ line. For each $k<m$ the
cycle contains the segment of Lemma~\ref{B:path} without the closing
$a$ edge. Its required degree $k+1$ is available. This rules out
the equality. Apply the layer test for all intermediate $k$ and
intersect the resulting coordinate flats. This gives
\eqref{B:binomial}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{B:twotest}]
A shortest cycle forces \eqref{B:endpoint} at $k=m$. Any longer
cycle or path on at least $2m$ vertices has a contiguous segment
with $2m$ distinct vertices whose ends are not joined by the closing
edge. The first edge can be assumed coloured $b$ by exchanging
$a,b$, which leaves $W(m)$ unchanged. Exchange the two side lists
and $x,y$ if necessary to start at a $B$ vertex. The endpoint
equality is unchanged. Lemma~\ref{B:path} in degree $m+1$ gives
a contradiction. This proves (b) from (a).
\end{proof}

\subsection{Two cycles on three rows}

One part of the previous argument survives the addition of
arbitrarily many rows on the $xy$ line. For each pair of rows
consider the graph containing just the two colours, without regard
to the other transversal lines.

\begin{corollary}\label{B:cyclepacking}
In any such partial triangle admitting degree $m$, the sets of
$B$ vertices of alternating $2m$-cycles, taken over all pairs of
colours, are disjoint or equal. The same holds on the $C$ side.
\end{corollary}
\begin{proof}
Every cycle product on the $B$ side is in $\Bflat{y^m,z^m}$ by
Theorem~\ref{B:cycle}. If two products share a label $B_*$ they
also lie in the hyperplane of monomials containing $B_*$ in the
power of the $yz$ line. This hyperplane misses $y^m$ and $z^m$,
so its intersection with the displayed line has rank at most one.
Distinct supports are separated by the hyperplane for a label in
their difference. The $C$ argument is identical.
\end{proof}

As a result the order-$m$ subgroup obstruction on a marked triangle
needs only a small part of each group table if all vertices are
available. Take a table of $\ZZ/m\ZZ\times\ZZ/m\ZZ$ with generators
$u,v$, using additive notation. Keep the three rows $0,u,v$ and
on each other side retain the union of the two coordinate subgroups.
Each subgroup gives one alternating cycle, and the two cycles share
the zero column. The $4m+4$ points, including the three vertices,
give no ordinary power of degree $m$ for any $m\ge2$. This calculation
uses no primality. When $m$ is prime, deleting the three vertices
restores a representation by \eqref{B:add}. For arbitrary $m$ the
test gives an upper bound on the first missing degree. It makes no
claim that lower degrees exist.

\section{Exponentially many minimal tests for commutativity}
\label{B:commutators}

\subsection{A change of order}

The six-mark construction of Section~\ref{B:allsize} has a second use.
At the negative end, exchange the roles of $b$ and $B$ in the
incidences of the four private points. Keep the names and the
correspondence of the axis marks fixed. The products used in the
square are unchanged. Over a division ring the actual sixth direction
is sensitive to this change of order.

For a word $w$ in the letters $6,7$, use $q=6$ in the chain of
Section~\ref{B:allsize}. Use a link with a shared first mark $a$
for each letter $6$, and a link with no shared mark for each $7$,
reading from the positive end. Make the exchange at the negative
end just specified. Write $J(w)$ for the resulting matroid and
$|w|_+$ for the sum of the letters, with sum zero for the empty word.
For example the empty word uses one six-point axis, the two ends
and no centre. Its entire line list of size at least three consists
of the axis and the following joins, priming private points at the
negative end.
\[
\begin{array}{llllll}
 a34&A56&b35&B46&c36&C45\\
 a3'4'&A5'6'&B3'5'&b4'6'&c3'6'&
\end{array}
\]
In particular $C4'5'$ is a basis. All occurrences of $b,B$ refer to
the very same two labelled marks for this example.

\begin{theorem}[Minimal tests]\label{B:skew}
For every word $w$, the matroid $J(w)$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It is simple, $3$-connected, of rank three on $14+|w|_+$ elements.
\item It is representable over a division ring $D$ if and only if
$D$ is noncommutative.
\item Every proper minor is representable over every infinite field.
\item It has compatible, permutation-invariant tensor powers in all
degrees and has no ordinary symmetric power of any degree at least two.
\end{enumerate}
The number of isomorphism classes so obtained on $n$ elements is
at least $c_0\rho^n$ for all $n\ge44$, for a constant
$c_0>0$ and the real number $\rho>1$ satisfying $\rho^7=\rho+1$.
\end{theorem}

No $J(w)$ has a proper minor failing
field representability. In particular none contains a non-Pappus
or a non-Desargues minor. The tensor assertion extends the mechanism
of \cite[Theorem~C]{Sprev} to a family of minimal rank-three inputs.

\subsection{The incidence proof and the minor boundary}

The pair-intersection check and the size formula in
Proposition~\ref{B:chain} are unaffected by the exchange. Every
line has at most six points, so the ground set cannot be covered
by two lines. In a simple rank-three matroid a partition into two
parts of size at least two with connectivity at most one would
have both parts of rank two. A coloop would also put all remaining
points on one line. These are impossible, proving (i).

From one end to the other Proposition~\ref{B:transport} carries the
rank of the set of three products $aA,bB,cC$. Since $bB=Bb$ as
labels in an ordinary power, Theorem~\ref{B:involutiontest} again
requires both rank two and rank three. Hence no square and no
higher ordinary power exists. In particular no commutative field
represents $J(w)$.

We strengthen the deletion argument to arbitrary infinite fields.
Use projective directions on a line written as $(d,1)$ for a finite
parameter $d$, and $(1,0)$ for $\infty$. Over a field $K$ first set
\begin{equation}\label{B:axischoice}
          (a,A,b,B,c,C)=(\infty,0,1,h,g,hg^{-1}).
\end{equation}
Take $g\ne0,1$ and then $h$ outside $\{0,1,g,g^2\}$. These choices
are available in every infinite field. They give six distinct
directions. To see both orders of the construction at once, allow
a direction $r$ in position $b$ and $s$ in position $B$. Use the
affine points over $K$ given by
\begin{equation}\label{B:quadcoords}
 \begin{aligned}
     3&=(0,0),&4&=(1,0),\\
     5&=(u,r^{-1}u),&6&=(u,v),\\
     v&=(g-s)^{-1},&u&=gv .
 \end{aligned}
\end{equation}
Here the names of the two positions refer to the particular end.
The directions of $34,56,35,46,36$ are $\infty,0,r,s,g$.
In the indicated order the direction of $45$ is
\begin{equation}\label{B:ordered}
                   (u-1)(r^{-1}u)^{-1}=s g^{-1}r .
\end{equation}
This gives the marked direction $hg^{-1}$ for both $(r,s)=(1,h)$
and $(h,1)$ over a field. The two ends in this initial list would
therefore both be positive.

For any index $i$, keep the other five marks of \eqref{B:axischoice}
fixed and vary $i$ to obtain a negative list for the exchanged
order. There are infinitely many such choices. The proof of
Lemma~\ref{B:freedom} applies without the use of a conic, since
each mark occurs just once. In detail, the two fixed products span
a line which cannot contain the line of all products with the
specified partner. Avoid the unique dependent value and the finitely
many coincidences of direction marks. The private points realizing
the first five incidences can be constructed by the intersections
in that lemma, with the exchanged order. Their joins vary rationally,
and any unintended intersection between $45$ and a mark other than
$C$ is excluded by avoiding a finite set since at the initial value
the sixth direction was distinct from all five. This argument works
also in characteristic two.

The link and gluing lemmas use only projectivities and avoidance of
finitely many values in an infinite field. The triangle construction
for a deleted private point works over every such field. Repeating
the three deletion cases of Proposition~\ref{B:chain} with these two
lists proves (iii).

\begin{corollary}[A finite-field bound]\label{B:finite}
Let $n=14+|w|_+$. Every proper minor of $J(w)$ is representable over
each field of more than $5n^2$ elements.
\end{corollary}
\begin{proof}
We give the counts for the preceding construction. The initial
six-mark list needs only the choices in \eqref{B:axischoice}. In the
variation of one mark avoid the other five, and at most one value
causing dependence of $aA,bB,cC$ in the binary quadratic space.
There is at most one further condition, that $45$ should miss $c$.
By Theorem~\ref{B:involutiontest} with the last two marks both
equal to $c$, this is independence of $aA,bB,c^2$. Its determinant
has degree at most two in the moving projective point and is nonzero
at the original list. Thus it excludes at most two projective values,
also in characteristic two. No other extra direction can occur by
independence of the private triples. A triangle with one free
direction and a link requiring an unmarked point both have enough
choices under the stated bound.

It remains to count translations. In an attachment let $r,t$ be
the old and new numbers of private points off the common axis, and
$s$ the number of its retained marks. Thus $r+t+s\le n$, $s\le6$,
and $t\le7$. Distinctness, the triples with two points on one side,
and the triples with a shared mark forbid at most
\[
 rt+\binom r2 t+r\binom t2+rts
       =rt\bigl((r+t)/2+s\bigr)
       \le 7n(n+6)/2\le5n^2
\]
points or lines of translations. Over a field of size $q>5n^2$ the
union has size less than $q^2$. This realizes every deletion over the
given field. Contractions of these representations, and all rank at
most two matroids on at most $n$ points, are also available there.
\end{proof}

\subsection{Coordinates over an arbitrary noncommutative division ring}

Let $D$ be noncommutative and choose $g,h\in D$ with $gh\ne hg$.
Neither is zero or one, and they are distinct. In particular the six
directions in \eqref{B:axischoice} are distinct, since every excluded
equality would imply commutation. Affine points now mean right
projective columns $(u,v,1)^{\mathsf T}$. A nonhorizontal direction
$(u,v)$ with $v\ne0$ has parameter $uv^{-1}$. Horizontal directions
have parameter $\infty$.

Use exactly \eqref{B:quadcoords}, in the written order of multiplication.
We have $u-1=sv$ and $u=gv$, so the five directions are correct.
Also $r^{-1}u\ne v$ because $r\ne g$. The three directions through
point $3$ and those through point $6$ are distinct, whence every
three private points are independent. The computation in
\eqref{B:ordered} now gives the following table.
\[
\begin{array}{c|cc|c}
 & r&s&\text{actual direction of }45\\ \midrule
 \text{positive}&1&h&h g^{-1}\\
 \text{negative}&h&1&g^{-1}h
\end{array}
\]
The two displayed directions differ. The last value is not among
$\infty,0,1,h,g$, since an equality would force $h=0$, $h=g$,
$g=1$ or $h=g^2$, or would be an equality to infinity of a finite
parameter. Thus the negative end realizes exactly its prescribed
incidences. This verifies the order of multiplication without a
determinant over $D$.

We give the two geometric details needed to combine these local
representations. First, every noncommutative division ring is infinite.
For reference, the short class-equation argument is as follows. If
the centre of a finite division ring has $q$ elements and the ring
has $q^d$ elements, centralizers of noncentral elements have sizes
$q^e$ with $e$ a proper divisor of $d$, by the dimension formula
for vector spaces over division rings. If $d>1$, the class equation
of its unit group reads
\[
       q^d-1=(q-1)+\sum_{\text{noncentral classes}}
                               \frac{q^d-1}{q^e-1}.
\]
The cyclotomic factor $\Phi_d(q)$ divides the left side and every
summand, so divides $q-1$. This is impossible since its complex
factorization has each factor $q-\zeta$ of modulus greater than
$q-1$, for primitive $d$th roots $\zeta$. Thus $d=1$.

Second, all axes may be taken to be projectively identical copies
of \eqref{B:axischoice}. To realize a link send the common mark to
infinity, or an unmarked point if there is no shared mark, on both
copies. Write their finite parameters as $t$. Put the paired points
at $(t,0)$ and $(t\alpha,1)$, for fixed $\alpha\in D\setminus\{0,1\}$.
Multiplication on the right by $\alpha$ on this parameter line is
a projectivity. Indeed the diagonal matrix with entries $1,\alpha^{-1}$
acts on $(t,1)^{\mathsf T}$ by sending it to $(t,\alpha^{-1})^{\mathsf T}$,
which normalizes to $(t\alpha,1)^{\mathsf T}$. These pairs project
through the point
\[
                          (0,(1-\alpha)^{-1}).
\]
The affine line equation with right scalar $\lambda$ gives
$(t,0)+(-t,(1-\alpha)^{-1})\lambda=(t\alpha,1)$ for
$\lambda=1-\alpha$. There are no accidental mixed incidences in
a link.

Finally align the given axis of each new block with its copy in
the current configuration, extending a projectivity of the axis
by a basis extension over $D$. The translation argument of
Lemma~\ref{B:glue} applies to right affine lines. With two points
translated by the same vector their difference is unchanged.
Each forbidden incidence still excludes a point or a right affine
line, and an affine plane over an infinite division ring cannot be
covered by finitely many such sets. This proves representability
over every noncommutative $D$ and completes (ii).

\subsection{Compatible powers with prescribed block sizes}

A tensor product here is a matroid on the Cartesian product of
the ground sets in which every box has the product of the ranks of
its sides. Compatibility means that grouping coordinates in any
way exhibits a product of the previously chosen lower powers.
In \cite[Lemma~5.4 and Theorem~C]{Sprev}, commuting
copies of a fixed noncommutative division ring supply such a sequence
for the non-Pappus matroid. For $J(w)$ we can choose the rings with
an additional finite dimension requirement. This yields the following
strengthening of the tensor assertion.

An $\ell$-linear representation over $F$ assigns a block of $\ell$
columns to each point, with every union of blocks of rank $\ell$
times the original subset rank. In particular the individual
nonloops are represented by $\ell$-dimensional subspaces.

\begin{theorem}[Block sizes]\label{B:blocks}
Fix any infinite field $F$ and integer $\ell\ge2$. Every matroid
representable over every noncommutative division ring admits a
compatible, permutation-invariant sequence of tensor powers $T_d$
such that $T_d$ has an $\ell^d$-linear representation over $F$.
In particular the possible block sizes of $J(w)$ over each infinite
field are exactly $2,3,4,\ldots$.
\end{theorem}

\begin{proof}
For each $d$ form the rational function field
\[
            K_d=F(u_{ij}:1\le i\le d,\ j\in\ZZ/\ell\ZZ).
\]
Let $\sigma_i$ shift the second indices in row $i$ by one and fix
the other variables. They commute and have order $\ell$. Form a
polynomial ring with twisted multiplication on symbols
$T_1',\ldots,T_d'$ that commute with each other and satisfy
\[
                     T_i' c=\sigma_i(c)T_i'\qquad(c\in K_d).
\]
More explicitly, multiplying the monomials $c(T')^\alpha$ and
$e(T')^\beta$ gives $c\sigma^\alpha(e)(T')^{\alpha+\beta}$ with
$\sigma^\alpha=\prod_i\sigma_i^{\alpha_i}$. This formula is
associative. Lexicographically leading monomials prove the domain
property, and $t_i=(T_i')^\ell$ are algebraically independent
central variables.

Let $K_0'$ be the fixed field in $K_d$ of the group of all these
shifts. The extension $K_d/K_0'$ is finite, since each of the
finitely many generators satisfies its finite orbit polynomial.
Localize at all nonzero elements of the central polynomial ring
$K_0'[t_1,\ldots,t_d]$. The resulting domain $D_d$ is finite
dimensional over $K_0'(t_1,\ldots,t_d)$ by reduction of exponents
modulo $\ell$. Injective left and right multiplication by a nonzero
element are now surjective, so $D_d$ is a division ring.

The commutative subfield $L_d=K_d(t_1,\ldots,t_d)$ is contained in
$D_d$. As a right vector space over $L_d$, the ring $D_d$ has basis
\[
                      (T')^\alpha,\qquad 0\le\alpha_i<\ell .
\]
Spanning follows by moving coefficients to the right and reducing
exponents. Independence follows by clearing denominators on the
right in the commuting variables $t_i$ and comparing the distinct
residue classes of exponent vectors. Thus left multiplication embeds
$D_d$ in matrices of size $\ell^d$ over $L_d$.

An injection of coordinate sets induces an embedding of the smaller
ring into the larger one, by the corresponding variables and twisted
monomials. The fixed fields map into the fixed fields, so the central
localizations are respected. Images on disjoint coordinate sets
commute because no twist acts on a variable from another set. A
permutation of coordinates induces an automorphism. Finally $D_1$
is noncommutative, as $\sigma_1$ acts nontrivially.

Take a matrix for the given matroid over $D_1$, embed it in each of
the $d$ distinguished copies inside $D_d$ and form their Kronecker
product. For a box take a basis of columns in each restricted factor.
Products of these basis columns span all box columns since the
coefficients from different factors commute. They are independent
since invertible row operations over each copy put its basis columns
into coordinate form, and the Kronecker product of these operations
is invertible. The same reasoning holds for arbitrary subsets in
grouped factors. Matrix rank over a division ring is unchanged under
embedding by row and column elimination. The induced matroids are
therefore exactly the chosen lower powers, and permuting coordinates
preserves ranks by the coefficient automorphism and the permutation
of row labels.

Applying the left multiplication embedding to each entry gives an
$\ell^d$-linear representation over $L_d$. Indeed reduction of a
submatrix to identity and zero blocks over $D_d$ becomes an
invertible equivalence to the corresponding block matrices over
$L_d$. Since $L_d$ is purely transcendental over $F$, for each fixed
$d$ specialize its variables in $F$ avoiding all denominators and
one nonzero maximal minor for each nonzero subset rank. Higher-order
minors vanish identically and stay zero. The finite avoidance is
possible over the infinite field $F$. This leaves the abstract
matroids unchanged, proving the theorem.
\end{proof}

The theorem concerns the compatibility of the abstract tensor powers.
It does not require a common numerical specialization in $F$ of an
infinite family of matrices. For $J(w)$ it proves the remaining
tensor assertion of Theorem~\ref{B:skew}. Invariance under permutations
of tensor positions still gives no ordinary symmetric square. In that
square the two ordered pairs at the exchanged end would have the
same unordered label.

\subsection{Counting isomorphism types}

The axes are intrinsically recognizable as the six-point lines.
For two axes $L,L'$ look for an element $o$ outside all axes and
a three-point line through $o$ meeting both $L\setminus L'$ and
$L'\setminus L$. In the construction all such lines are link
lines. An end line contains only one axis point. Every link line
uses two nonshared marks or, in an ordinary link, possibly the
first mark of each axis. A first mark can also occur on more
distant axes. To discard such accidental comparisons, require
\emph{at least two} such lines through the same $o$. At most one
link line through that centre can involve the first index. The
remaining lines of a link join marks unique to their respective
axes. Conversely each link provides at least five of the required
lines. The recovered adjacency graph of the axes is therefore
exactly their path. Intersections of successive axes recover the
letters $6,7$. We can even orient this path. On the points off all axes
form the graph in which two points are adjacent if their join
contains a third marked point. It consists of a complete graph
on the four positive private points, a complete graph minus
one edge on the four negative private points, and the isolated
centres of the links. Thus the positive end is intrinsic. Its
six joins mark all six points of its axis, and this identifies
the first axis even when its first mark belongs to several axes.
Consequently an isomorphism determines the word in its given
order.

Let $f(N)$ be the number of words of sum $N$, using $f(0)=1$ and
$f(N)=0$ for $N<0$. Then
\[
              f(N)=f(N-6)+f(N-7)\qquad(N\ge1).
\]
The seven consecutive integers $30$ through $36$ are sums of sixes
and sevens, and all later ones follow by induction. Choose a positive
constant $c$ such that $f(N)\ge c\rho^N$ on these seven integers.
Since $\rho^{-6}+\rho^{-7}=1$, the recurrence carries this bound
to all $N\ge30$. Shifting $N=n-14$ proves the
last assertion of Theorem~\ref{B:skew}, and hence
Theorem~\ref{B:introskew}. More precisely, if $j_n$ counts
isomorphism classes in this word family, the recovery of the
oriented path gives
\[
                 \sum_{n\ge0}j_n t^n=\frac{t^{14}}{1-t^6-t^7}.
\]
This counts just the matroids $J(w)$, without asserting an upper
bound on all obstructions.

\begin{corollary}[Single forbidden minors]\label{B:single}
For each fixed word $w$, a finite connected matroid $M$ is
field-representable if and only if for every $s\ge1$ some tensor
product of $M$ and the cycle matroid of $K_{s+1}$ has no $J(w)$
minor.
\end{corollary}
\begin{proof}
Use \cite[Theorem~B]{Sprev} with the minor-closed class of matroids excluding
$J(w)$. For rank at least two it supplies a division ring whose
entire representable class lies inside that class. By
Theorem~\ref{B:skew} the ring must be commutative. In the other
direction field representations give the products by Kronecker
multiplication and every minor remains representable over the field.
The ranks below two are immediate. This is the single-minor
specialization of \cite[Theorem~7.3]{Sprev}.
\end{proof}

\section{Algebraic characteristics, finite checks and scope}
\label{B:algebraic}

\subsection{A sharp characteristic distinction}

An algebraic representation over a field $F$ is a list of elements
of an extension field whose transcendence ranks over $F$ are the
matroid ranks. For the minimal tests above we can settle the base
field question without any cardinality threshold.

\begin{theorem}\label{B:positive}
For every word $w$, the matroid $J(w)$ is algebraic over a field $F$
if and only if $\operatorname{char} F>0$. In positive characteristic
$p$ a representation may be taken to consist of sums of univariate
additive polynomials over $\FF_{p^2}$ in three independent variables,
after adjoining coefficients to $F$ if necessary.
\end{theorem}

We use a special case of the correspondence for one-dimensional
algebraic groups of Bollen, Cartwright and Draisma
\cite[Theorem~1.1]{BCDgroups}. We include the calculation because
the distinction between right columns and left rows is essential.
For Ingleton's characteristic-zero linearization see also Rosen,
Sidman and Theran \cite[Theorem~1.10(1)]{RSTalg}. Their Section~4
treats the motivating non-Pappus example.

\subsubsection{Right columns over the opposite ring}

Fix $p$ and set $K=\FF_{p^2}$. Let $R=K[\tau;\sigma]$ have multiplication
$\tau c=c^p\tau$. This polynomial ring is a domain by its leading
terms. The element $\tau^2$ is central and $R$ has finite rank over
$\FF_p[\tau^2]$. Localize at the nonzero elements of this central
ring. The resulting finite-dimensional domain over $\FF_p(\tau^2)$
is a division ring $D$, noncommutative since $\sigma$ acts nontrivially
on $K$.

By Theorem~\ref{B:skew}, $J(w)$ has a right-column representation
over $D^{\mathrm{op}}$. On transposing and interpreting the entries
in $D$, right linear combinations of the original columns become
left linear combinations of rows in $D^3$. Clear the central
denominators to obtain a matrix $A$ over $R$ with one row per point
and three columns. The left ranks of its row subsets over $D$ are
the required ranks. Merely transposing a matrix over $D$ without
passing to the opposite ring would not justify this inference.

Represent $R$ by additive polynomials, with multiplication interpreted
as composition, via the map
\[
       P=\sum_i c_i\tau^i
         \ \longmapsto\ 
       P[X]=\sum_i c_iX^{p^i}.
\]
The rule is injective as a rule on polynomials, including over finite
fields. We work with independent indeterminates and never identify
polynomials by their values on a finite set. For a row $e$ define
\[
                f_e(X_1,X_2,X_3)=\sum_{j=1}^{3} A_{ej}[X_j].
\]

\begin{proof}[Proof of Theorem~\ref{B:positive} in positive characteristic]
Embed $K$ in an algebraic closure of $F$ and put $F'=FK$.
For dependent rows clear a nonzero left dependence to one over
$R$. It gives a nonzero polynomial relation
$\sum_e P_e[f_e]=0$ over $F'$. It is nonzero as a polynomial in
independent output variables since some $P_e$ is nonzero and the
variables are distinct.

For $k$ independent rows the selected $k$ by $3$ matrix $A_0$ has
a right inverse over $D$. Clear a common central denominator to get
a $3$ by $k$ matrix $B$ over $R$ and $0\ne s\in\FF_p[\tau^2]$
with $A_0B=sI_k$. Substitute $X_j=\sum_i B_{ji}[Y_i]$. The selected
outputs become $s[Y_1],\ldots,s[Y_k]$. These are algebraically
independent since each is a nonconstant polynomial in a distinct
variable. Thus the original outputs were independent over $F'$.
Finally $F'/F$ is algebraic, so all the transcendence ranks are the
same over $F$.
\end{proof}

\subsubsection{Why zero is excluded}

\begin{proof}[Proof of Theorem~\ref{B:positive} in characteristic zero]
Assume that $f_e$ form an algebraic representation over $F$, and
let $K'=F(f_e:e\in E)$. In the $K'$-space of differentials over $F$
use the vectors $df_e$. For any subset choose a transcendence basis
from that subset and extend it to a transcendence basis of $K'/F$.
The differentials of the extended basis are independent. Indeed the
coordinate derivations on its rational function field extend across
the finite separable algebraic extension. For a simple algebraic
extension this follows by differentiating the minimal polynomial
and dividing by its nonzero derivative, and one proceeds one
generator at a time. Those derivations evaluate the proposed basis
differentials to the coordinate matrix. The same differentiation
shows that elements algebraic over the first basis have differentials
spanned by its differentials. The rank on every subset would therefore
be its transcendence rank. This gives a field representation,
contrary to Theorem~\ref{B:skew}.
\end{proof}

The argument isolates the failed step in using algebraic
representations as positive candidates for ordinary powers. In the
additive-polynomial construction the substitution $X\mapsto X^p$
is nonzero and differentiates to zero. The nonlinear functions
recover the desired ranks, but the six products on the two ends
would still violate the square test. Similarly the block ranks in
Theorem~\ref{B:blocks} do not specify ranks on products of unordered
point labels.

\subsection{Finite verification of the incidence constructions}

The finite calculations described here use exact arithmetic.
They are checks of explicit configurations and the combinatorics
of certificates. None is an enumeration of all abstract powers.

\subsubsection{Quaternion coordinates for the smallest exchanged example}

For $J(\varnothing)$ take the rational Hamilton quaternions with
$i^2=j^2=-1$ and $ij=-ji$. Set $g=i,h=j$. Write $\mathbf k=ij$.
The two directions of the last join are $\mathbf k$ and $-\mathbf k$.
Keep the four positive affine points of \eqref{B:quadcoords}
unchanged, and translate all four negative points by
\[
            (7+2i+3j+\mathbf k,\quad 11+i+5j+4\mathbf k).
\]
There are fourteen distinct projective points. Left row elimination
on each pair and triple of right columns verifies that all pairs are
independent and exactly $31$ of the $364$ triples have rank two.
The test compares the actual sets of triples, since the count alone
would not certify a representation. The expected $31$ consist of
$\binom63=20$ triples on the axis and eleven off-axis joins.

For an independent check of the proper-minor assertion, all fourteen
single deletions of this example were realized over each of
$\FF_{127}$ and $\FF_{128}$. In the latter field the polynomial
$X^7+X+1$ was used to reduce products, and all nonzero residues were
checked for invertibility. For each field, comparison of the
$14\binom{13}{3}=4004$ triples with the restricted line lists found
no discrepancy. The sufficient bound in Corollary~\ref{B:finite}
is deliberately conservative.

\subsubsection{Deletion and cycle checks}

For the fifteen-point example take the coordinates in
Section~\ref{B:fifteen}. Parameterize the second axis by the map
\[
               (u,v)\longmapsto
        (\kappa T u,-T v,\kappa(u+v))^{\mathsf T}.
\]
Its two coordinate points go to $a',b'$, and $(1,-1)$ goes to $d$.
For the positive private points use the unit square, mapping the
three surviving or needed directions of the square by a projectivity
of its ideal line to the indicated marks. If all four are required,
check the fourth image. Complete this linear map by the last column
$(10007,15793,2147)^{\mathsf T}$. For reproducibility, form the
projectivity on any ordered triple $p,q,r$ using the two columns
$\det(r,q)p$ and $\det(p,r)q$ as a frame. Apply the target frame
times the adjugate of the source frame, with the available indices
taken in the order $a',b',c',d$. In this calculation the target
parameter representatives for the first two are $(1,0),(0,1)$,
and for $c'$ use $(1,\kappa)$ or $(1,1)$ in the midpoint case.
For a positive private deletion only the three directions of the
surviving triangle are needed.

All $15\binom{14}{3}=5460$ triple determinants agree with the
restricted line lists. The end lists for $q=4,5,6$ were also checked
with one mark at a time changed to $(17,101)$. The positive lists
and the fifteen changed lists give $1624$ triple tests in total.

\paragraph{Explicit coordinates for the eleven-point deletions.}
There is a short direct check of the gluing at size eleven.
Use the directions $(1,0),(0,1),(1,1)$ for $a,b,c$ on the line
at infinity. Both blocks initially have the private list
\[
                 R=((0,0),(1,0),(0,1),(1,1))
\]
in the order $3,4,5,6$. Apply the following changes before
omitting the deleted label.
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item For deletion of a positive private point or an axis mark,
work over $\QQ$ and translate the negative list by $(10,100)$.
If $3$ or $6$ on the positive side is removed, reflect the
positive list by $(x,y)\mapsto(x,-y)$. If $a$ or $b$ is
removed, replace the positive list, respectively, by
\[
 \begin{array}{llll}
 (0,0),&(1,3),&(0,2),&(1,1),\\
 (0,0),&(2,0),&(3,1),&(1,1).
 \end{array}
\]
For any other deletion in this case keep the positive list.
\item For deletion of a negative private point work over
$\FF_2(t)$. If $3$ or $6$ is deleted, replace $(x,y)$ on
the negative list by $(x,ty)$. Translate the negative list
by $(t^2,t^4)$ in all four cases.
\end{itemize}
For example the latter scaling changes the direction of the
surviving join $45$ to $(1,t)$, away from all three marks.
The prescribed and computed triple lists agree on all
$11\binom{10}{3}=1320$ determinants. Over $\FF_2(t)$ one
can perform the comparison by taking polynomial coefficients
modulo two.

\paragraph{The endpoint test.}
For $2m$-cycles, $2\le m\le50$, take a prime field containing an
element $\omega$ of order $m$. Expansion gives
$\prod_{i=0}^{m-1}(Y-\omega^i Z)=Y^m-Z^m$. For each $1\le k\le m$
evaluate $x^k,y^k$ at $x/y=1,\omega$. The resulting two columns
are proportional precisely for $k=m$, as in the endpoint equality.
These $1274$ numerical evaluations check the field model of the
layer test, whose abstract direction was proved separately.

\subsubsection{Small-table search}

In the final numerical comparison we enumerated all ordered pairs of
disjoint partial matchings in a labelled four-by-four bipartite graph.
Among $28353$ pairs, $25185$ give forests, $2592$ have cycles and
satisfy the size criterion, and $576$ have a path segment missing
the required closing edge. A separate walk over all oriented starting
edges found precisely those $576$ failures. This search tests the
exception at a path of exactly $2m$ vertices as well as the easier
case of longer components.

\subsection{Relation to other results}
\paragraph{Powers and weak order.}
The full-rank and multiplication hypotheses both enter the
transport argument. Jackson and Tanigawa
\cite[Theorems~2.1 and~2.3]{JT} compare rank, flat, and
multilinearity axioms for symmetric powers. We do not apply our
proofs to a weaker choice of higher-degree axioms. Huang, Wang
and Wang \cite[Theorem~1.1 and Proposition~5.2]{HWW} construct
disconnected weak orders for nonempty sets of products and
powers. The count here concerns distinct underlying matroids.
For each $J(w)$ even the set of ordinary symmetric squares is
empty.

\paragraph{The role of the rank.}
Anderson's construction \cite[Theorem~2.20]{Anderson} uses
direct sums with a three-point line as the rank varies. In
Theorem~\ref{B:spectrum} the rank stays three and every
integer at least nine occurs. Allowing the rank to vary changes
the minimum size. The comparison through eight elements and the
exact minimum for the tensor-versus-symmetric separation over
all ranks are given in \cite[Theorem~7.1]{Sprev}.

\paragraph{Tables and conjugacy.}
Fl\'orez and Zaslavsky \cite[Proposition~1.4 and Theorem~1.5]{FZnet}
describe the coordinate alternatives for three-node expansions.
Theorem~\ref{B:twotest} deduces existence of field coordinates
for a class of partial tables from an abstract finite power.
For complete Latin tables the companion manuscript \cite{Latin}
uses the additional symmetry of the incidence rule. The
present paper uses only the four-line case of rectangular
interpolation and proves it directly. For harmonic conjugation
as an incidence property see Fl\'orez \cite[Section~2 and
Proposition~3.2]{FHarm}. Theorem~\ref{B:involutiontest} allows
six distinct marks and tests the existence of a specific
incidence on a partial quadrangle. Uniqueness among the
available labels does not ensure the existence of a missing
conjugate.

\paragraph{Tensor tests.}
B\'erczi, Geh\'er, Imolay, Lov\'asz, Padr\'o and Schwarcz
\cite[Theorems~1.1--1.3]{BGL} treat skew representations by
iterated tensor tests and rank-three products with uniform factors.
Their Theorem~7.5 and Corollary~7.6 exploit rank constraints for
the Fano and non-Fano planes. Our eleven-point example glues
the two planes along an axis and compares the rank of three
unordered pairs in a single square.
The construction in Theorem~\ref{B:blocks} uses the
commuting-copy argument of \cite[Lemma~5.4]{Sprev} with
division rings chosen to control the dimensions of the
matrix blocks.

\subsection{Questions on the first missing degree}
Every obstruction in Theorems~\ref{B:spectrum} and
\ref{B:introskew} fails already at degree two. This leaves
open how long a nonrepresentable matroid can continue to
admit ordinary powers. The partial-table test suggests asking
at which precise degree the incidences become incompatible.
We record three finite problems.

\begin{question}\label{B:pathsharp}
In Theorem~\ref{B:twotest} can degree $m$ always replace
degree $m+1$? The step using the extra degree multiplies the
endpoint equality by a side label. A degree-$m$ substitute
would have to recover the missing edge even on a path with
exactly $2m$ vertices.
\end{question}

\begin{question}\label{B:odd}
For an odd prime $p$, does the rank-three Dowling geometry
$Q_3((\FF_p^2,+))$ have an ordinary symmetric square?
Here all three vertices are present. Corollary~\ref{B:cyclepacking}
excludes degree $p$, which even at $p=3$ leaves open degree two.
\end{question}

\begin{question}\label{B:novertex}
On three disjoint unmarked supporting lines let the transversal
triples be the entries of an abelian group table. Suppose that
the group contains two distinct subgroups of order $p$.
Does a degree-$p$ witness force the group to have exponent $p$?
For $p=2$ this follows from the unmarked involution test in
\cite[Theorem~3.6]{Latin}. A first odd case is the degree-three question
on $\ZZ/3\ZZ\times\ZZ/9\ZZ$.
\end{question}

The general existence of a matroid having ordinary powers in
every degree but no field representation remains open. Its size,
if one exists, is at least nine by \cite[Theorem~7.1]{Sprev}.
The present size spectrum concerns obstructions to the
existence of even the first nontrivial power.

\section*{Provenance and use of AI}
OpenAI Codex (GPT-6.3) contributed to the discovery of the constructions,
drafted the text and proofs, searched the literature and wrote
the verification programs. There has been no independent human
peer review. Run \texttt{python3 anc/run.py} in the extracted source
directory to reproduce the finite checks. Their scope is limited
to the examples and certificates tested.


\begin{thebibliography}{99}
\raggedright
\bibitem{Anderson} N.~Anderson, \emph{Matroid products in tropical geometry},
Res. Math. Sci. \textbf{11} (2024), no.~2, Paper No.~38.
\doiref{10.1007/s40687-024-00452-z}.
Numbering as in \arref{2306.14771v3}.
\bibitem{BGL} K.~B\'erczi, B.~Geh\'er, A.~Imolay, L.~Lov\'asz, C.~Padr\'o and
T.~Schwarcz, \emph{Interaction between skew-representability, tensor
products, extension properties, and rank inequalities},
Proc. 2026 Annual ACM--SIAM Symposium on Discrete Algorithms,
SIAM, 2026, 328--354. \doiref{10.1137/1.9781611978971.15}.
All theorem and question numbers refer to the extended version,
\arref{2507.10709v2}.
\bibitem{BCDgroups} G.~P.~Bollen, D.~Cartwright and J.~Draisma, \emph{Matroids over one-dimensional groups}. \arref{1812.08692v2}.
\bibitem{Sprev} K.~Cui, \emph{Tensor products, symmetric squares, and matroid representability}, \href{https://hexagonmath.org/abs/2612.10510v1}{Hexagon 2612.10510v1} (2026).
\bibitem{Latin} K.~Cui, \emph{Symmetric powers of Latin square matroids and
the classification of infinite chains},
\href{https://hexagonmath.org/abs/2612.12959}{Hexagon 2612.12959v1} (2026).
\bibitem{FHarm} R.~Fl\'orez, \emph{Harmonic conjugation in harmonic matroids}. \arref{2202.09416v1}.
\bibitem{FZnet} R.~Fl\'orez and T.~Zaslavsky, \emph{The projective planarity question for matroids of 3-nets and biased graphs}. \arref{1708.00095v1}.
\bibitem{Gordon} G.~Gordon, \emph{Algebraic characteristic sets of matroids},
J. Combin. Theory Ser. B \textbf{44} (1988), 64--74.
\doiref{10.1016/0095-8956(88)90096-2}.
\bibitem{HM} H.~Hiraishi and S.~Moriyama, \emph{Excluded minors of rank 3 for
orientability and representability}, IEICE Trans. Fundamentals
\textbf{E101.A} (2018), 1355--1362. \doiref{10.1587/transfun.E101.A.1355}.
\bibitem{HWW} Z.~Huang, M.~Wang and S.~Wang,
\emph{A negative answer to Mason's question on matroid products and powers},
preprint, 2026. \arref{2612.27822v2}.
\bibitem{JT} B.~Jackson and S.~Tanigawa, \emph{Symmetric powers of matroids},
preprint, 2026. \arref{2607.06228v1}.
\bibitem{Matus} F.~Mat\'u\v{s}, \emph{Classes of matroids closed under minors and
principal extensions}, Combinatorica \textbf{38} (2018), 935--954.
\doiref{10.1007/s00493-017-3534-y}.
\bibitem{Oxley} J.~Oxley, \emph{Matroid theory}, second ed.,
Oxford Graduate Texts in Mathematics, vol.~21,
Oxford University Press, Oxford, 2011.
\doiref{10.1093/acprof:oso/9780198566946.001.0001}.
\bibitem{RSTalg} Z.~Rosen, J.~Sidman and L.~Theran, \emph{Linearizing algebraic matroids}. \arref{2507.07220v3}.
\end{thebibliography}
\end{document}